\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\hypersetup{pdftitle={Nine divisibilities from incomplete Legendre integrals},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\proofat}[1]{\hfill\textup{\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\DD}{\mathbb Z[1/2]}
\title[Nine divisibilities from Legendre integrals]{Nine binomial divisibilities from incomplete Legendre integrals}
\date{December 30, 2026}
\subjclass[2020]{Primary 11B65. Secondary 11A07, 33C05, 33E05}
\keywords{Central binomial coefficient, divisibility, Legendre differential equation, Laurent polynomial, constant term}
\begin{document}
\begin{abstract}
We study the integer divisibilities in five conjectures of Zhi-Wei Sun. We give a common proof for nine weighted convolutions at arbitrary positive lengths. Their normalized generating functions are linear combinations of Wronskians of complete and incomplete Legendre integrals. A constant-term argument removes the odd denominators of a family of polynomial Wronskians. We determine the exact reduced denominator of every coefficient of these Wronskians by counting binary carries. At the two odd bases the factor at 2 requires a different expansion, in which a sum indexed by powers of two cancels a rational term. The rational functions used in the proof and the finite identities verifying them are given explicitly.
\end{abstract}
\maketitle
\enlargethispage{6pt}
\tableofcontents
\section{Introduction}
Put
\[
 B_j=\binom{2j}{j},\qquad
 p_j(x)=\sum_{\ell=0}^j B_\ell^2 B_{j-\ell}x^{j-\ell}
 \quad(j\ge0).
\]
For integers $x,m,a,b$ and $n\ge1$ write
\begin{equation}\label{sum}
 S_n=\sum_{j=0}^{n-1}(aj+b)m^{n-1-j} B_jp_j(x),
 \qquad C_n=\frac{2S_n}{nB_n}.
\end{equation}
The parameters of $C_n$ will always be those of a single row.
For a prime $p$ write $v_p$ for the valuation on rational numbers
normalized by $v_p(p)=1$, with $v_p(0)=+\infty$, and $\Zp$ for the
ring of $p$-adic integers. The notation $[z^i]f$ means the coefficient
of $z^i$ in $f$. The letters attached to a number distinguish the two bases in the order of \cite{Sun}.

\begin{introtheorem}\label{main}
Let $c$ be the positive multiplier in the chosen row of Table~\ref{tab}. For every such row and every positive integer $n$,
\[
 c\,n\binom{2n-1}{n-1}\ \bigm|\ S_n.
\]
Equivalently, $C_n/c$ is an integer. \proofat{finish}
\end{introtheorem}
\begin{table}[ht]
\centering
\caption{The nine normalizations in Theorem~\ref{main}.}\label{tab}
\begin{tabular}{crrrrr}
\toprule
Row&$x$&$m$&$a$&$b$&$c$\\ \midrule
42&4&$-192$&4&1&1\\
43a&$-14$&$-225$&17&$-224$&8\\
43b&18&289&15&$-256$&8\\
44a&$-32$&$-576$&20&$-11$&1\\
44b&36&640&3&$-2$&2\\
46a&$-392$&$-6336$&5&$-32$&4\\
46b&396&6400&66&$-427$&1\\
47a&$-896$&$-18432$&34&$-7$&1\\
47b&900&18496&24&$-5$&1\\
\bottomrule
\end{tabular}
\end{table}

Since $B_n=2\binom{2n-1}{n-1}$, the divisors for 43a and 43b are
$4nB_n$, that for 44b is $nB_n$, and that for 46a is $2nB_n$.
These distinctions matter already at $n=1$, where $C_1=b$.
In rows 42, 44a, 46b, 47a and 47b the divisor is
$n\binom{2n-1}{n-1}$. Thus row 42 gives exactly part (ii) of
Conjecture 42 in \cite[pp.~37--41]{Sun}. The two rows for each of
43, 44, 46 and 47 give both divisibilities in its part (iii).
The trace and dilation statements of 42(i), and the prime-length
evaluations of 43, 44, 46 and 47 in parts (i) and (ii), are separate
questions. None of these assertions is used here.

The main obstacle is division by a number whose odd prime factors vary with the length. For example, the recurrence for $C_{n+1}$ below involves division by $2n+1$. Our approach converts that division into integration with a variable endpoint. A single coefficient estimate suffices for all the odd primes. To state it put
\[
 b_j=B_j/4^j,\qquad F(z)=\sum_{j\ge0}b_j^2z^j,\qquad
 A_j(z)=\sum_{\ell=0}^j b_{\ell}b_{j-\ell}z^\ell.
\]
The subscript on $b_j$ distinguishes it from the constant weight $b$.
A prime on a series denotes differentiation in $z$. We write
$\DD$ for the rational numbers whose reduced denominator is a power of two.
\begin{introtheorem}\label{odd}
For every $j\ge0$ one has
\begin{equation}\label{quot}
 W_j(z):=\frac{F A_j'-F'A_j}{2j+1}\in\DD[[z]].
\end{equation}
\proofat{ghost}
\end{introtheorem}

The estimate for odd primes combines with an exact calculation at
two. For a nonnegative integer $n$ let $s(n)$ count the ones in its
binary expansion, with $s(0)=0$. In the next statement and its proof
$m$ denotes a coefficient index independent of the bases in Table~\ref{tab}.

\begin{introtheorem}[Exact denominators]\label{exact}
For integers $j\ge0$ and $m\ge1$ put
\[
 E_{j,m}=4^j16^m[z^{m-1}]W_j,\qquad
 \nu_{j,m}=s(j)+2s(m)+v_2(m).
\]
Then $E_{j,m}$ is a nonzero integer, and
\begin{align}
 v_2(E_{j,m})&=\nu_{j,m},\label{valuation}\\
 (2j+1)E_{j,m}&\equiv -m B_j B_m^2
       \pmod{2^{\nu_{j,m}+v_2(m)+2}}.\label{leading}
\end{align}
Consequently the reduced denominator of $[z^{m-1}]W_j$ is exactly
$2^{2j+4m-\nu_{j,m}}$. The additive constant $2$ in the exponent of
\eqref{leading} is best possible uniformly in $j,m$.
\proofat{valproof}
\end{introtheorem}

Theorem~\ref{exact} refines the coefficient estimate in
Theorem~\ref{odd}. Only the latter is needed for the nine
divisibilities, whose factor at two requires a separate argument.
We prove Theorem~\ref{odd} using the decomposition of powers of
Laurent polynomials into ghost terms of Mellit and Vlasenko
\cite[\S2]{MV}. The variable $z$ must be raised to its $p$th power along with the Laurent variable. We include that step and the passage from a finite string of digits to $F$. All the calculations are formal. An integral of a power series denotes its primitive with zero constant term. Roots of series with constant term one are taken with constant term one.

\begin{center}
\begin{tikzpicture}[n/.style={draw,align=center,font=\footnotesize,rounded corners=2pt,minimum height=9mm,text width=3.85cm},g/.style={n,very thick,fill=black!7},a/.style={-{Stealth[length=1.8mm]}}]
\node[n] (l) at (0,0) {Normalized recurrence\\Section~\ref{eq}};
\node[n] (m) at (4.65,0) {Rational endpoints\\Sections~\ref{moving} and~\ref{functions}};
\node[n,draw=citeblue,dashed,text=citeblue] (r) at (9.3,0) {Ghost terms\\Mellit and Vlasenko \cite{MV}};
\node[n] (w) at (2.32,-1.42) {Wronskian formula\\Proposition~\ref{cert}};
\node[g] (b) at (9.3,-1.42) {Odd denominators\\Theorem~\ref{odd}};
\node[n] (d) at (0,-2.9) {The factor at two\\Section~\ref{binary}};
\node[n] (o) at (4.65,-2.9) {Application at odd primes\\Proposition~\ref{oddG}};
\node[g] (c) at (2.32,-4.32) {Nine divisibilities\\Theorem~\ref{main}};
\node[n] (p) at (9.3,-4.32) {Binary carries\\Section~\ref{valproof}};
\node[g] (f) at (9.3,-2.9) {Exact denominators\\Theorem~\ref{exact}};
\foreach \i/\j in {l/w,m/w,r/b,w/d,w/o,b/o,d/c,o/c,b/f,p/f} \draw[a] (\i)--(\j);
\end{tikzpicture}

{\footnotesize The dashed box indicates the external method.
Shading marks the three theorems.}
\end{center}
\section{A differential equation for the quotients}\label{eq}
Put $C_0=0$ and $S_0=0$. Separating the last summand in \eqref{sum} gives
\[
 S_{n+1}=mS_n+(an+b)B_np_n(x).
\]
Substitute $S_n=nB_n C_n/2$ and divide by $B_n$. Since
$(n+1)B_{n+1}/(2B_n)=2n+1$, we obtain
\begin{equation}\label{rec}
 (2n+1)C_{n+1}=\tfrac12 mn C_n+(an+b)p_n(x)\quad(n\ge0).
\end{equation}
Use the abbreviations
\[
 X=x/4,\quad M=m/64,\quad Y=1-Xz,\quad Z=1-Mz,\quad
 D=zYZ,\quad \theta=z\,d/dz .
\]
We use $\sqrt{D}=\sqrt z\sqrt{Y}\sqrt Z$ in the ring of series in
$\sqrt z$. Derivatives may lie in the corresponding Laurent series
field, with $(\sqrt z)'=1/(2\sqrt z)$. Define
\[
 P=\sum_{n\ge0}p_n(x)(z/16)^n,\qquad
 G=\sum_{n\ge0}C_{n+1}(z/16)^n .
\]
The two factors in $P$ are $\sum B_\ell^2(z/16)^\ell=F$ and
$\sum B_j(xz/16)^j=(1-xz/4)^{-1/2}$. Hence $P=F/\sqrt Y$.
Summing \eqref{rec} gives
\[
 (2\theta+1)G=2Mz(\theta+1)G+(a\theta+b)P.
\]
Indeed $mn/2$ contributes $(mz/32)(\theta+1)$ after the shift by one.
Moving the term with $G$ to the left gives
$2Z\theta G+(1-2Mz)G$.
Since $(zZ)'=1-2Mz$, division by $\sqrt{zZ}$ gives
\[
 (2\sqrt{zZ}\,G)'=(azP'+bP)/\sqrt{zZ}.
\]
Now $(z/\sqrt{zZ})'=1/(2Z\sqrt{zZ})$. Integrating the first summand by parts therefore gives
\begin{equation}\label{parts}
 2\sqrt{zZ}\,G=\frac{azF}{\sqrt D}
       +\int_0^z \frac{F(v)R(v)}{\sqrt{D(v)}}\,dv,
 \qquad R=b-\frac{a}{2Z}.
\end{equation}
Indeed,
\[
 \int_0^z \frac{avP'(v)}{\sqrt{vZ(v)}}\,dv
 =\frac{azP(z)}{\sqrt{zZ(z)}}
   -\int_0^z\frac{aP(v)}{2Z(v)\sqrt{vZ(v)}}\,dv .
\]
The two boundary terms at zero vanish since each has order at least $1/2$.

\section{A variable endpoint}\label{moving}
Let $H=z(1-z)$ and let $L f=(Hf')'-f/4$. The ratio
$b_{n+1}/b_n=(n+1/2)/(n+1)$ gives
\[
 [z^n]LF=(n+1)^2 b_{n+1}^2-(n+1/2)^2b_n^2=0 .
\]
Here and below $s$ used as a formal variable or an endpoint is
distinct from the digit count of an integer. For this variable put
\[
 g(s,z)=\frac{1}{\sqrt{(1-s^2)(1-zs^2)}},\qquad
 \Phi(s,z)=\int_0^s g(u,z)\,du.
\]
Let $w\in z\mathbb Q[[z]]$ have nonzero linear coefficient $k$. We work temporarily over a field containing $\sqrt k$ and set
\[
 q=\sqrt{w/(kz)},\qquad s(z)=\sqrt{k}\sqrt z\,q,\qquad
 \phi(z)=\Phi(s(z),z),\qquad \Omega=H(F\phi'-F'\phi).
\]
These compositions exist since $s(z)$ has positive order. Differentiating the last determinant gives
\begin{equation}\label{wr}
 \Omega'=F(H\phi')'-\phi(HF')'=F L\phi.
\end{equation}
Also $\Omega$ has zero constant term. The sign chosen for $\sqrt k$ cancels from $\Omega/\sqrt k$.

\begin{lemma}\label{endpoint}
Define the following rational expression in $w$ and its derivatives,
\begin{align}
 \mathcal C(w)={}&-\frac{w(1-w)}{4(1-zw)}+
 \frac H2 w''+\frac{1-2z}{2}w' \notag\\
 &+H\left\{\frac{ww'}{2(1-zw)}-
 \frac{(w')^2}{4}\left(\frac1w-\frac1{1-w}-\frac z{1-zw}\right)\right\}.\label{C}
\end{align}
Then
\[
 L\phi=\frac{\mathcal C(w)}{s\sqrt{1-w}\sqrt{1-zw}},
 \qquad \mathcal C(w)(0)=k/4.
\]
\end{lemma}
\begin{proof}
First keep the endpoint fixed and indicate the operator in this convention by $L_z$. From
$g_z/g=u^2/(2(1-zu^2))$ and
$g_{zz}/g=3u^4/(4(1-zu^2)^2)$ we get
\[
 \frac{4L_z g}{g}=
 \frac{3H u^4+2(1-2z)u^2(1-zu^2)-(1-zu^2)^2}{(1-zu^2)^2}
 =-\frac{1+(2z-2)u^2-zu^4}{(1-zu^2)^2}.
\]
On differentiating $u(1-u^2)^{1/2}(1-zu^2)^{-3/2}$ in $u$ and dividing by $g$, the numerator over the same denominator is
$(1-2u^2)(1-zu^2)+3zu^2(1-u^2)$. Thus integration gives
\begin{equation}\label{fixed}
 L_z\Phi(s,z)=-\frac{s\sqrt{1-s^2}}{4(1-zs^2)^{3/2}} .
\end{equation}
For a moving endpoint the first derivative adds $g s'$ and the second adds $2g_zs'+g_s(s')^2+g s''$. Consequently
\[
 L\phi=L_z\Phi+H(2g_zs'+g_s(s')^2+gs'')+(1-2z)gs'.
\]
Multiply this equality by $s/g$. The first term becomes $-w(1-w)/(4(1-zw))$. Use
\[
 ss'=w'/2,\qquad ss''=w''/2-(w')^2/(4w),\qquad
 g_s/g=s/(1-w)+zs/(1-zw).
\]
Here $2s(g_z/g)s'=ww'/(2(1-zw))$, and the term involving $g_s$ contributes $(w')^2(1/(1-w)+z/(1-zw))/4$. These are exactly the terms in \eqref{C}. The only constant terms are $k/2$ from $(1-2z)w'/2$ and $-k/4$ from $-H(w')^2/(4w)$.
\end{proof}

\begin{proposition}\label{cert}
Suppose that for finitely many indices $i$ we have rational functions $w_i$ as above with slope $k_i$, constants $d_i$, and rational functions $\rho_i$ regular at zero with $\rho_i(0)=1$. Suppose
\begin{align}
 \mathcal W_i&=\frac{4\mathcal C(w_i)}{k_i\rho_i},&
 k_iD\mathcal W_i^2&=w_i(1-w_i)(1-zw_i),\label{square}\\
 \sum_i d_i\rho_i&=R.\label{linear}
\end{align}
Let $q_i,s_i,\phi_i,\Omega_i$ be the earlier $q,s,\phi,\Omega$
formed using $w_i,k_i$. Then
\begin{equation}\label{GF}
 G=\frac{aF}{2\sqrt Y Z}+\sum_i\frac{2d_i\Omega_i}{\sqrt{k_i}\sqrt z\sqrt Z}.
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{endpoint}, $\mathcal W_i(0)=1$. The square identity therefore implies the equality with the required sign,
\[
 s_i\sqrt{1-w_i}\sqrt{1-zw_i}=\sqrt{k_i}\sqrt D\,\mathcal W_i.
\]
Substituting in the lemma gives $L\phi_i=\sqrt{k_i}\rho_i/(4\sqrt D)$.
By \eqref{wr}, the primitive in \eqref{parts} is $\sum_i 4d_i\Omega_i/\sqrt{k_i}$, since the derivatives agree by \eqref{linear} and the constants vanish. Dividing by $2\sqrt{zZ}$ gives \eqref{GF}.
\end{proof}

\section{Explicit rational functions}\label{functions}
For each index use two rational constants $u_i,v_i$ and take
\[
 \rho_i=1+u_i\frac{Xz}{Y}+v_i\frac{Mz}{Z}.
\]
Table~\ref{data} gives the functions for row 42 and the first base of each pair. To keep the polynomials short write $J_r=1+rz$ and
$E=17+3646z+194481z^2$.
\begin{table}[ht]
\centering\small
\caption{Data for the first bases. Each line gives one endpoint.}\label{data}
\renewcommand{\arraystretch}{1.85}
\begin{tabular}{clrrrr}
\toprule
Row&$w_i$&$k_i$&$d_i$&$u_i$&$v_i$\\ \midrule
42&$4z/J_1^2$&4&$-1$&0&2\\
43a&$z(64+225z)/(4+13z)^2$&4&$-480$&$9/8$&$17/15$\\
&$-z(176+625z)^2/[128(2+7z)(8+25z)^2]$&$-121/64$&$495/2$&$24/11$&$119/55$\\
44a&$9z/J_8$&9&$-45$&1&$10/9$\\
&$-8zJ_9/J_7^2$&$-8$&24&$15/8$&$5/3$\\
46a&$99z/J_{98}$&99&$-495/4$&1&$100/99$\\
&$-zE^2/(J_{63}^2J_{95}^2J_{98})$&$-289$&$357/4$&$165/119$&$70/51$\\
47a&$1024z/J_{256}^2$&1024&$-72$&$15/16$&$17/16$\\
&$-1024zJ_{324}^2/(J_{144}^2J_{224})$&$-1024$&48&$45/32$&$119/96$\\
\bottomrule
\end{tabular}
\end{table}

Use a star for all the quantities of the second base. In each pair
$x^*=4-x$ and $m^*=64-m$, so $X^*=1-X$ and $M^*=1-M$.
The factors $X-1,M-1,2b-a$ are nonzero by Table~\ref{tab}. With $\tau=z/(z-1)$ set
\begin{align}
 w_i^*&=\frac{w_i(\tau)}{1-z+z w_i(\tau)},&
 k_i^*&=-k_i,&
 d_i^*&=d_i\frac{2b^*-a^*}{2b-a},\label{star}\\
 u_i^*&=u_i\frac{X}{X-1},&
 v_i^*&=v_i\frac{M}{M-1}.\notag
\end{align}
In particular the four rows of starred coefficients are
\[
\begin{array}{c|rr|rr|rr}
 &d_1^*&d_2^*&u_1^*&u_2^*&v_1^*&v_2^*\\ \hline
43&-544&561/2&7/8&56/33&15/17&315/187\\
44&-15/2&4&8/9&5/3&1&3/2\\
46&-1650&1190&98/99&70/51&1&231/170\\
47&-51&34&14/15&7/5&18/17&21/17
\end{array}
\]

\begin{lemma}\label{verify}
All the entries specified by Table~\ref{data} and \eqref{star} satisfy \eqref{square} and \eqref{linear}.
\end{lemma}
\begin{proof}
Since $1/Z=1+Mz/Z$, the three sums to check in \eqref{linear} are as follows.
\[
\begin{array}{c|rrr}
 &\sum d_i &\sum d_i u_i &\sum d_i v_i\\ \hline
42&-1&0&-2\\
43\mathrm a&-465/2&0&-17/2\\
44\mathrm a&-21&0&-10\\
46\mathrm a&-69/2&0&-5/2\\
47\mathrm a&-24&0&-17
\end{array}
\]
For instance $-480\cdot9/8+(495/2)\cdot24/11=-540+540$.
For the other bases the first sum acquires the factor $(2b^*-a^*)/(2b-a)$, the second stays zero, and the third becomes $-a^*/2$ by the identity
$aM(2b^*-a^*)=a^*(M-1)(2b-a)$ from Table~\ref{tab}.

For clarity we give the unsquared witnesses for the remaining calculation.
The successive values of $4\mathcal C/(k\rho)$ on the nine lines of Table~\ref{data} are
\begin{align*}
 &\frac{1-z}{J_1^3},\\
 &\frac{16(1-z)(4+15z)}{(4+13z)^3},
 \quad\frac{(16+65z)(176+625z)(128+624z+625z^2)}
 {176(2+7z)^2(8+25z)^3},\\
 &\frac{1-z}{J_8^2},\quad\frac{J_3 J_{11}}{J_7^3},\\
 &\frac{1-z}{J_{98}^2},\quad
 \frac{(1+302z+20433z^2)E(1+207z+12671z^2+194481z^3)}
 {17J_{63}^3 J_{95}^3 J_{98}^2},\\
 &\frac{1-256z}{J_{256}^3},\quad
 \frac{J_{324}J_{624}(1+256z+10368z^2)}
 {J_{144}^3J_{224}^2}.
\end{align*}
Here are details of the polynomial verification. Write the proposed $w$ as $N/T$, let $U=T-N$, $V=T-zN$, $J=N'T-NT'$, and $K=J'T-2JT'$. Then $w'=J/T^2$ and $w''=K/T^3$. With $P_0=YZ+uXzZ+vMzY$, the two checks for each displayed witness $W$ reduce, after clearing its denominator, to
\begin{align*}
 k zYZ T^3 W^2&=NUV,\\
 kP_0 T^3 NUV W&=YZ\big\{-N^2U^2T^2+2H K NUV\\
 &\quad+2(1-2z)J TNUV+2H N^2 UJT\\
 &\quad-HJ^2(UV-NV-zNU)\big\}.
\end{align*}
Indeed the second equality multiplies $4\mathcal C=k\rho W$ by $YZ T^3 NUV$. These identities follow by multiplication with the displayed factors. For example in row 42,
$U=(1-z)^2$, $V=(1-z)J_3$, $J=4(1-z)J_1$, $K=8(z-2)J_1^2$, and $\rho=(1-3z)/J_3$.
Thus $NUV=4z(1-z)^3J_3$ and $4\mathcal C=4(1-z)(1-3z)/(J_1^3J_3)$.
The remaining lines require only the same two polynomial checks.
For each displayed $W$ one may write $W=W_1/W_2$, multiply the first
identity by $W_2^2$ and the second by $W_2$, then compare each
coefficient by polynomial multiplication. The accompanying program
also evaluates the original rational identities directly over $\mathbb Q(z)$.

For the starred lines there is a shorter verification. Write $A=1-z+zw(\tau)$. In the defining integral at parameter $\tau$ make the change
\[
 u=\frac{\sqrt{1-z}\,v}{\sqrt{1-zv^2}},\quad
 1-u^2=\frac{1-v^2}{1-zv^2},\quad
 1-\tau u^2=\frac1{1-zv^2},\quad
 \frac{du}{dv}=\frac{\sqrt{1-z}}{(1-zv^2)^{3/2}}.
\]
The transformed upper endpoint satisfies $v^2=w(\tau)/A$. Choose the new square root so that $\sqrt{k}\sqrt{\tau}=\sqrt{-k}\sqrt z/\sqrt{1-z}$. The resulting function is
$\phi^*(z)=(1-z)^{-1/2}\phi(\tau)$.
For $h=(1-z)^{-1/2}$, direct differentiation gives
\[
 L(h f(\tau))=-(1-z)^{-3/2}(Lf)(\tau).
\]
Indeed $\tau'=-(1-z)^{-2}$, $\tau''=-2(1-z)^{-3}$, and the coefficients of $f'',f',f$ on the left are respectively
$z(1-z)^{-7/2},-(1+z)(1-z)^{-5/2},(1-z)^{-3/2}/4$.
Now $Y(\tau)=Y^*/(1-z)$, $Z(\tau)=Z^*/(1-z)$ and $\rho(\tau)=\rho^*$.
Since $kD(\tau)=(-k)D^*/(1-z)^3$, the formula for $L\phi$ gives
$L\phi^*=\sqrt{-k}\rho^*/(4\sqrt{D^*})$, with the negative sign from the operator canceled by the change from $\sqrt k/\sqrt{\tau}$ to $\sqrt{-k}/\sqrt z$. Lemma~\ref{endpoint} implies \eqref{square}. Equivalently, the new witness is $W(\tau)/A^2$, obtained by inserting $1-w^*=(1-z)(1-w(\tau))/A$ and $1-zw^*=(1-z)/A$ in the first polynomial check.
\end{proof}

\section{A coefficient estimate for the complete period}\label{ghost}
We prove Theorem~\ref{odd}. For a Laurent polynomial in $u$ let $\CT$ select the coefficient of $u^0$. Put
\[
 \Lambda(z,u)=\frac{1+z}{2}+\frac{1-z}{4}(u+u^{-1}).
\]
Then
\begin{equation}\label{ct}
 A_j(z)=\CT\Lambda(z,u)^j.
\end{equation}
In fact, with $\alpha=(1+z)/2$ and $\beta=(1-z)/4$, the constant term of $(1-t\Lambda)^{-1}$ is
\[
 \frac1{1-\alpha t}\sum_{m\ge0}B_m
 \left(\frac{\beta t}{1-\alpha t}\right)^{2m}
 =\frac1{\sqrt{(1-\alpha t)^2-4\beta^2t^2}}
 =\frac1{\sqrt{(1-t)(1-zt)}} .
\]
Only even powers contribute, with $\CT(u+u^{-1})^{2m}=B_m$.
Expanding the final two factors proves \eqref{ct}.

Fix an odd prime $p$ and put $h=(p-1)/2$, $N_\ell=(p^\ell-1)/2$ for $\ell\ge0$. Work over $\Zp[[z]]$, the power series ring over the $p$-adic integers, and use $\sigma f=f(z^p)$, also replacing $u$ by $u^p$ when present. All congruences of series are coefficientwise. Write $j_i=\lfloor j/p^i\rfloor$ for the upper part of an integer $j$. The condition $p^r\mid2j+1$ says that the lowest $r$ digits are all $h$, since the unique residue is $N_r$.

\begin{lemma}\label{block}
There exist polynomials $I_i(z)\in p^{i-1}\Zp[z]$, depending on $p$ but independent of $j$ and $r$, for which
\begin{equation}\label{cuts}
 A_j\equiv\sum_{i=1}^r I_i\,\sigma^i A_{j_i}\pmod{p^r}
 \quad\text{if }p^r\mid 2j+1,\quad r\ge1.
\end{equation}
\end{lemma}
\begin{proof}
Set $R_0=\Lambda$ and
$R_v=\Lambda^{p^v}-(\sigma\Lambda)^{p^{v-1}}$ for $v\ge1$.
Reduction in characteristic $p$ gives $R_1\equiv0\bmod p$. If $A-B$ is divisible by $p^s$ for $s\ge1$, the binomial expansion of $(B+(A-B))^p$ shows that $A^p-B^p$ is divisible by $p^{s+1}$. Thus $p^v\mid R_v$. The Laurent exponents in $R_v$ lie between $-p^v$ and $p^v$.

Write $j=\sum_{\nu=0}^{l-1}e_\nu p^\nu$ in base $p$. Expand each of the $e_\nu$ labeled copies at position $\nu$ using the telescoping sum
\[
 \Lambda^{p^\nu}=\sum_{v=0}^\nu \sigma^{\nu-v}R_v.
\]
Indeed the negative term at $v\ge1$ cancels the positive term at
$v-1$ after applying the indicated powers of $\sigma$.
In one term of the product a copy with choice $v$ covers the cuts
$\nu-v+1,\ldots,\nu$, where cut $i$ separates positions below $i$ from the others. A zero choice covers no cuts. At an uncovered cut $i$ the upper product is a polynomial in $u^{p^i}$, because every upper choice satisfies $\nu-v\ge i$. The lower product has absolute Laurent exponents at most
$\sum_{\nu<i}e_\nu p^\nu\le p^i-1$. The only way the two exponents can sum to zero is for both to be zero. Hence the constant term factors there.

Choose the first uncovered cut $i$, allowing $i=l$. The lower copies must cover all $i-1$ internal cuts since the upper ones cannot reach across cut $i$. Their total choice $\sum v$ is at least $i-1$, giving the factor $p^{i-1}$. Above the cut the choices, after subtracting $i$ from the positions, are unrestricted. Their sum gives $\sigma^i A_{j_i}$. For $i\le r$ the lower digits are precisely $i$ copies of the digit $h$. Define $I_i$ as the sum of the lower constant terms with every internal cut covered for this string. Terms with $i>r$ vanish modulo $p^r$. This proves \eqref{cuts}.
\end{proof}

For example, take $p=3$, $r=2$ and $j=N_2=4$, with both digits
equal to one. Then $I_1=A_1$ and the only product with no uncovered
internal cut uses the choice $v=1$ at the upper digit. Directly,
\[
 A_1=(1+z)/2,\qquad
 A_4=\frac{35+20z+18z^2+20z^3+35z^4}{128},
 \qquad I_2=A_4-A_1\sigma A_1=\frac{3(1-z)^4}{128}.
\]
If $\sigma$ acted only on $u$, the coefficient of $z$ in the proposed
remainder $A_4-A_1^2$ would be $-44/128$, a unit at three. Thus the
substitution on $z$ is essential even for the first two digits.

\begin{lemma}\label{ratio}
If $\ell\ge r\ge1$ and $p^r\mid 2j+1$, then
\begin{equation}\label{ratioeq}
 A_j\equiv\frac{A_{N_\ell}}{\sigma A_{N_{\ell-1}}}
               \sigma A_{j_1}\pmod{p^r}.
\end{equation}
\end{lemma}
\begin{proof}
The constant term of $A_{N_\ell}$ in $z$ is $b_{N_\ell}$. Doubling its index creates no carry in base $p$. More explicitly, the factorial valuation is
$\sum_{a\ge1}(\lfloor2N_\ell/p^a\rfloor-2\lfloor N_\ell/p^a\rfloor)=0$
since the lower $a$ digits have value at most $(p^a-1)/2$. Thus every denominator in \eqref{ratioeq} is a unit. For $r=1$, \eqref{cuts} for $j$ and $N_\ell$ with $I_1=A_h$ gives the assertion.

Suppose the assertion holds through $r-1$. For $2\le i\le r$, apply it successively at $j_s$ and $N_{\ell-s}$ for $s=1,\ldots,i-1$. These have at least $r-s$ prescribed digits. The index left after discarding the first $s$ digits of $N_\ell$
is exactly $N_{\ell-s}$. After applying $\sigma^s$ to the congruence and dividing by $\sigma^s A_{N_{\ell-s}}$, the result is
\[
 \frac{\sigma^s A_{j_s}}{\sigma^s A_{N_{\ell-s}}}
 \equiv
 \frac{\sigma^{s+1} A_{j_{s+1}}}{\sigma^{s+1} A_{N_{\ell-s-1}}}
 \pmod{p^{r-s}} .
\]
The difference between the quotients at $s=1$ and $s=i$ is the
sum of these $i-1$ differences, whose weakest exponent is $r-i+1$. Hence in the $i$th term of \eqref{cuts} we may replace $\sigma^i A_{j_i}$ by
\[
 \sigma^i A_{N_{\ell-i}}\,
 \frac{\sigma A_{j_1}}{\sigma A_{N_{\ell-1}}}
\]
because $I_i$ supplies the remaining $i-1$ powers. The replacement is exact for $i=1$. Summing and using \eqref{cuts} for $N_\ell$ gives \eqref{ratioeq}. In particular no inverse of $A_{j_1}$ is required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{odd}]
For $m$ fixed and $N=N_\ell\ge m$,
\[
 [z^m]\frac{A_N}{b_N}
 =b_m\frac{b_{N-m}}{b_N}
 =b_m\prod_{i=0}^{m-1}\frac{N-i}{N-i-1/2}.
\]
As $\ell\to\infty$, $N\to-1/2$ in $\Zp$. The limiting denominators are $-1-i\ne0$ in the field of $p$-adic numbers, so the limit of this coefficient is
$b_m\prod_{i=0}^{m-1}(i+1/2)/(i+1)=b_m^2$.
It follows that $A_{N_\ell}/b_{N_\ell}$ tends coefficientwise to $F$.
For a direct argument at finite level put $U_\ell=A_{N_\ell}/b_{N_\ell}$. The denominator has valuation zero. By \eqref{ratioeq},
\[
 \frac{A_j}{U_\ell}\equiv
 \frac{b_{N_\ell}}{b_{N_{\ell-1}}}\,
 \sigma\left(\frac{A_{j_1}}{U_{\ell-1}}\right)\pmod{p^r}\quad(\ell\ge r\ge1).
\]
We claim that $(A_j/U_\ell)'$ is divisible by $p^r$ for every $\ell\ge r$ whenever $p^r\mid2j+1$. For $r=0$ the claim holds since $U_\ell(0)=1$. For $r>0$, we have $2j+1=p(2j_1+1)$, so the claim for $r-1$ applies to $A_{j_1}/U_{\ell-1}$. Differentiate the displayed congruence. The coefficient ratio is constant in $z$ and $(\sigma f)'=p z^{p-1}\sigma(f')$. The additional factor of $p$ proves the claim. Taking $\ell$ to infinity gives $(A_j/F)'\equiv0\bmod p^r$. This limit commutes with inversion of the series because all constant terms are one, and with differentiation because each coefficient uses just one coefficient of the original series.
Multiplication by $F^2$ proves that $FA_j'-F'A_j$ is divisible by $p^{v_p(2j+1)}$. This holds at every odd prime. The coefficients are rational, so removing all odd denominators proves \eqref{quot}.
\end{proof}

\section{The exact denominator of each coefficient}\label{valproof}
In this section $m$ again denotes the positive coefficient index
in Theorem~\ref{exact}.

\subsection{Two elementary binary estimates}
For $n\ge0$ we have
\begin{equation}\label{binaryfact}
 v_2(n!)=\sum_{r\ge1}\lfloor n/2^r\rfloor=n-s(n),\qquad
 v_2(B_n)=2s(n)-s(2n)=s(n).
\end{equation}
Indeed a one at position $r$ in $n$ contributes $2^r-1$ to the sum
of the floors, and doubling shifts the expansion one place to the
left. For all $0<i\le n$, addition of $i$ and $n-i$ gives
\begin{equation}\label{carry}
 s(i)+s(n-i)-s(n)\ \ge\ \max\{0,v_2(n)-v_2(i)\}.
\end{equation}
To see this, each carry replaces two ones by one, so the left
side counts the carries. If $b=v_2(i)<a=v_2(n)$, then $n-i$
also has valuation $b$. At position $b$ the two ones produce a
carry. As each digit of $n$ through position $a-1$ is zero, the
incoming carry forces another outgoing carry until position $a$.
There are at least $a-b$ carries. If $b\ge a$ the nonnegativity of
the count suffices.

For $i\ge1$ and $b=v_2(i)$ we also have
\begin{equation}\label{size}
 s(i)\le i-b,\qquad 4i-2s(i)\ge 2i+2b\ge2+2b .
\end{equation}
In fact, writing $i=2^b u$ with $u$ odd gives $s(i)=s(u)\le u$
and $i-u=(2^b-1)u\ge b$.

\begin{proof}[Proof of Theorem~\ref{exact}]
We first compute the scaled numerator. In $FA_j'$ the term
$[z^i]A_j$ is multiplied by $i[z^{m-i}]F$. In $F'A_j$ the same
product of coefficients has multiplier $m-i$. Their difference
therefore gives
\begin{align}
 (2j+1)E_{j,m}&=\sum_{i=0}^{\min(j,m)}T_i,\label{scaled}\\
 T_i&=(2i-m)\,16^i B_i B_{j-i} B_{m-i}^2.\notag
\end{align}
The power $16^i$ remains because the two original denominators are
$4^j$ and $16^{m-i}$. Thus $(2j+1)E_{j,m}$ is integral, while
Theorem~\ref{odd} gives $E_{j,m}\in\DD$. As $2j+1$ is odd,
these two conclusions force $E_{j,m}$ to be an integer.

Set $a=v_2(m)$ and $D_0=s(j)+2s(m)$. At $i=0$ the summand is
$-mB_jB_m^2$, with valuation $D_0+a$ by \eqref{binaryfact}.
For $1\le i\le\min(j,m)$ set $b=v_2(i)$. The elementary bound
$s(i)+s(j-i)\ge s(j)$ and \eqref{carry} with $n=m$ give
\begin{align*}
 v_2(T_i)&\ge 4i+s(j)+2s(m-i)\\
 &\ge D_0+4i-2s(i)+2\max(0,a-b)\\
 &\ge D_0+2+2b+2\max(0,a-b)\\
 &\ge D_0+2a+2 .
\end{align*}
The third line uses \eqref{size}. The estimate includes $2i=m$,
when the summand is zero. For $j=0$ the positive-index sum is empty.
This proves \eqref{leading}. The initial summand has strictly
smaller valuation than all remaining summands. Division by the odd
integer $2j+1$ preserves this valuation, proving \eqref{valuation}.

Now $[z^{m-1}]W_j=E_{j,m}/2^{2j+4m}$. Since $s(j)\le j$,
$s(m)\le m$ and $v_2(m)\le m-1$, the asserted denominator exponent
is positive. Finally $j=m=1$ gives $T_0=-8$ and $T_1=32$, so
$E_{1,1}=8$ and the error in \eqref{leading} has valuation exactly
$5=\nu_{1,1}+v_2(1)+2$. This proves uniform sharpness.
\end{proof}

\subsection{The first correction}
The same count gives a refinement for individual indices.
\begin{corollary}\label{next}
Let $j,m\ge1$. Put $\epsilon_m=1$ when $m$ is even and
$\epsilon_m=0$ otherwise. Define
\[
 R_{j,m}=\nu_{j,m}+v_2(m)+2+v_2(j)+\epsilon_m,\qquad
 D_{j,m}=(2j+1)E_{j,m}+mB_jB_m^2 .
\]
Then
\[
 D_{j,m}\equiv32(2-m)B_{j-1}B_{m-1}^2
       \pmod{2^{R_{j,m}+1}}.
\]
In particular $v_2(D_{j,m})=R_{j,m}$ for $m\not\equiv2\pmod4$.
For $m\equiv2\pmod4$ the valuation is at least $R_{j,m}+1$.
\end{corollary}
\begin{proof}
Retain $a,b,D_0$ from the proof above and write $c_0=v_2(j)$.
For $i\ge2$ in \eqref{scaled} use \eqref{carry} for both $j$ and $m$,
as well as $v_2(2i-m)\ge\epsilon_m$. We obtain
\begin{align*}
 v_2(T_i)&\ge D_0+4i-2s(i)+2(a-b)+(c_0-b)+\epsilon_m\\
 &\ge D_0+2a+c_0+\epsilon_m+2i-b\\
 &\ge R_{j,m}+1,
\end{align*}
since $b\le i-1$ and $i\ge2$. Thus only $T_1$ remains in the
congruence. As $s(n-1)=s(n)+v_2(n)-1$ for positive $n$, its valuation
is $R_{j,m}+v_2(2-m)-\epsilon_m$. The last difference is zero for
$m$ odd or divisible by four and at least one otherwise, including
the zero summand for $m=2$.
\end{proof}

\section{Application at all odd primes}\label{apply}
\begin{proposition}\label{oddG}
In all nine rows $G$ belongs to $\DD[[z]]$.
\end{proposition}
\begin{proof}
Abbreviate $\DD$ by $R_0$ in this proof. Expanding $g$ in powers of $s^2$ gives
\[
 g(s,z)=\sum_{j\ge0}A_j(z)s^{2j},\qquad
 \Phi(s,z)=\sum_{j\ge0}A_j(z)\frac{s^{2j+1}}{2j+1}.
\]
The derivative with the endpoint moving includes $g(s,z)s'$. Subtracting $F'\phi$ from $F\phi'$ and using $s^{2j+1}=\sqrt{k}\sqrt z\,q w^j$ gives
\begin{align}
 \frac{d\Omega}{\sqrt k\sqrt z}={}&
 \frac{1-z}{2}F g(s,z)(d q+2zd q')\notag\\
 &+H\,d q\sum_{j\ge0}\frac{FA_j'-F'A_j}{2j+1}w^j.\label{oddapply}
\end{align}
Here $d$ denotes the constant attached to this endpoint, so
$d q'$ is the product of $d$ and $q'$. In fact
$s'=\sqrt{k}(q+2zq')/(2\sqrt z)$, explaining the first term.
The second term differentiates the coefficients $A_j$ at fixed $s$. All sums are locally finite since $w(0)=0$. By Theorem~\ref{odd} it suffices to check $w\in zR_0[[z]]$ and $d q\in R_0[[z]]$. Indeed $g(s,z)$ is then integral over this coefficient ring by the binomial expansion, and so are $1/\sqrt Y$, $1/Z$ and $1/\sqrt Z$ in \eqref{GF}.

Every $w$ in Table~\ref{data} has denominator with constant term a power of two. The square root with constant term one of any series in
$1+zR_0[[z]]$ belongs to the same ring. Indeed the coefficient
of degree $n\ge1$ in the square is twice the new coefficient plus
products of earlier ones. Division by two is allowed in $R_0$. The expressions for $q$ are
\begin{align*}
42:\ &1/J_1,\\
43\mathrm a:\ &\frac{\sqrt{1+225z/64}}{1+13z/4},\qquad
 \frac{1+625z/176}{(1+25z/8)\sqrt{1+7z/2}},\\
44\mathrm a:\ &1/\sqrt{J_8},\qquad \sqrt{J_9}/J_7,\\
46\mathrm a:\ &1/\sqrt{J_{98}},\qquad E/(17J_{63}J_{95}\sqrt{J_{98}}),\\
47\mathrm a:\ &1/J_{256},\qquad J_{324}/(J_{144}\sqrt{J_{224}}).
\end{align*}
The second endpoints of 43 and 46 have possible denominators 11 and 17. Both are canceled by the corresponding constants, since $495=45\cdot11$, $561=51\cdot11$, $357=21\cdot17$ and $1190=70\cdot17$. For the starred rows use
\[
 q^*(z)=\frac{q(\tau)}{\sqrt{(1-z)(1-z+zw(\tau))}} .
\]
The denominator has constant term one, and $\tau\in z\mathbb Z[[z]]$. The displayed divisibilities and \eqref{star} prove the required assertion for $d^*q^*$ and $w^*$. This establishes \eqref{oddapply} with coefficients in $R_0$ in every case.
\end{proof}
\section{The factor at two}\label{binary}
We return to the original meaning of $m$ in Table~\ref{tab}.
We use \eqref{binaryfact} and the inequality
$s(n_1+n_2)\le s(n_1)+s(n_2)$ for nonnegative integers, proved
by counting carries in Section~\ref{valproof}.

\subsection{The seven even bases}
For $n\ge1$, increasing $n-1$ to $n$ erases $v_2(n)$ final ones and adds one. Therefore
\[
 v_2(nB_n/2)=v_2(n)+s(n)-1=s(n-1).
\]
In these rows $2\mid x$ and $8\mid m$. The summand with index $\ell$ in $p_j(x)$ has valuation at least
\[
 2s(\ell)+s(j-\ell)+j-\ell\ \ge\ 2s(\ell)+2s(j-\ell)\ \ge\ 2s(j).
\]
The $j$th summand of $S_n$ consequently has valuation at least
$3s(j)+3(n-1-j)\ge3s(n-1)$. For $n\ge2$ this is at least $s(n-1)+v_2(c)$ because $v_2(c)\le2$. For $n=1$ we have $c\mid b$ directly. This proves the assertion at 2 in all seven rows.

\subsection{A second formula for the Wronskian}
When $m$ is odd the factor $m^{n-1-j}$ supplies no powers of two. We will instead exploit cancellation at the two bases $-225$ and $289$. For each endpoint put
\[
 Q_i=q_i\sqrt{(1-w_i)/Z},\qquad
 T=\frac{a}{2Z}+\sum_i\frac{d_i(1-z)w_i'}{k_i\mathcal W_i Z},
 \qquad I(z,w)=\int_0^z\frac{F(v)}{(1-vw)^{3/2}}\,dv.
\]
The last integral is computed with $w$ fixed, before substituting a function of $z$.

\begin{lemma}\label{alternative}
In the notation of Proposition~\ref{cert} one has
\begin{equation}\label{second}
 G=\frac{F}{\sqrt Y}T-\frac12\sum_i d_i Q_i I(z,w_i).
\end{equation}
\end{lemma}
\begin{proof}
Hold $s$ fixed. By \eqref{fixed} and the determinant differentiation in \eqref{wr},
\[
 H(F\partial_z\Phi-F'\Phi)
 =-\frac{s\sqrt{1-s^2}}4 I(z,s^2).
\]
Indeed the determinant at $z=0$ vanishes because $H(0)=0$ and both columns are regular as series in $z$ with coefficients in $\mathbb Q[[s]]$. Now substitute $s=s(z)$ and add the moving endpoint contribution $HFg(s,z)s'$. For the first term in the preceding equality multiplication by $2d/(\sqrt{k}\sqrt z\sqrt Z)$ gives $-d Q I/2$. For the added term use $s'=w'/(2s)$ and $s/g=\sqrt k\sqrt D\,\mathcal W$ from \eqref{square}. The result is
\[
 \frac{d H F w'}{\sqrt{k}\sqrt z\sqrt Z\,s/g}
 =\frac{F}{\sqrt Y}\frac{d(1-z)w'}{k Z\mathcal W}.
\]
Insert these contributions in \eqref{GF} to obtain \eqref{second}.
\end{proof}

\subsection{The rational terms at the odd bases}
Set $z=16t$. In the rest of this section each of $Y,Z,F,T,Q_i,w_i$ is evaluated at $16t$. In row 43a let $A=1+50t$ and $B=1+56t$. In row 43b let $L_0=1-110t+2754t^2$. Direct substitution into the endpoint formulas gives
\begin{align*}
43\mathrm a:\quad
 w_1&=\frac{16t(4+225t)}{(1+52t)^2},&
 4w_2&=-\frac{t(11+625t)^2}{A^2B},\\
 Q_1&=\frac{\sqrt{(1-16t)B}}{(1+52t)^2},&
 Q_2&=\frac{(1+65t)(11+625t)}{11 A^2 B},\\
43\mathrm b:\quad
 w_1&=\frac{16t(289t-4)}{(1-76t)^2},&
 4w_2&=\frac{t(11-801t)^2}{L_0^2},\\
 Q_1&=\frac{\sqrt{(1-16t)(1-72t)}}{(1-76t)^2},&
 Q_2&=\frac{\sqrt{1-16t}(1-81t)(11-801t)}{11L_0^2}.
\end{align*}
For instance $Z=1+225t/4$ in 43a and $Z=1-289t/4$ in 43b. Factoring $1-w_2$ gives respectively
\[
 \frac{(1+65t)^2 Z}{A^2B},\qquad
 \frac{(1-16t)(1-81t)^2Z}{L_0^2}.
\]
This explains why the denominators of $Z$ disappear from the $Q_i$. To see the same cancellation for $T$, one may use
\[
 ZT=\frac a2+\sum_i\frac{d_i(1-16t)}{16 k_i\mathcal W_i(16t)}
                  \frac{d}{dt}w_i(16t).
\]
With the witnesses of Section~\ref{functions}, the sum over a common denominator gives
\begin{align*}
43\mathrm a:\quad ZT&=-\frac{(4+225t)(56+7023t+217060t^2)}
 {(1+60t)(1+78t+1250t^2)},\\
43\mathrm b:\quad ZT&=-\frac{(4-289t)(64-6723t+163404t^2)}
 {(1-66t)(1-68t)} .
\end{align*}
In particular both expressions give $T/4\in\mathbb Z_2[[t]]$ and $T/4\equiv t\bmod2$. For example, division by $Z$ cancels $4+225t$ or $4-289t$ and
leaves a factor $-4$. After division by four, the remaining
denominators reduce to one and the numerators to $t$ modulo two. All square roots in the formulas for $Q_i$ have the form $\sqrt{1-4jt}$ or products of such roots with $j\in\mathbb Z$. Their integrality follows from
$\sqrt{1-4jt}=(1-4jt)\sum_{n\ge0}B_n j^nt^n\equiv1\bmod2$.
We have thus verified, for both rows,
\begin{align}
 Q_i,\ 4w_i&\in\mathbb Z_2[[t]],&
 Q_2&\equiv(1+t)^2,&4w_2&\equiv t(1+t)^2\pmod2.\label{mod2}
\end{align}
Finally $F(16t)=\sum B_n^2t^n\equiv1\bmod2$ and $Y=1-4xt$, so that $F/\sqrt Y\equiv1\bmod2$.

\subsection{The primitive modulo eight}
\begin{lemma}\label{two}
For $4w\in\mathbb Z_2[[t]]$ the series $I(16t,w)/16$ has 2-adic integral coefficients and satisfies
\[
 \frac{I(16t,w)}{16}\equiv
 t\sum_{r\ge0}(4wt)^{2^r-1}\pmod2.
\]
\end{lemma}
\begin{proof}
Expanding $(1-vw)^{-3/2}$ gives coefficient $(2k+1)b_k w^k$ at $v^k$, since the operator $1+2v\,d/dv$ sends $(1-vw)^{-1/2}$ to this power. We obtain
\[
 \frac{I(16t,w)}{16}=
 \sum_{n\ge0}\sum_{k=0}^n
 \frac{B_{n-k}^2(2k+1) B_k}{n+1}(4w)^k t^{n+1}.
\]
The scalar multiplying $(4w)^k t^{n+1}$ has valuation
\[
 2s(n-k)+s(k)-v_2(n+1)\ \ge\ s(n-k)+s(n)-v_2(n+1)
 \ \ge\ s(n-k).
\]
Here $v_2(n+1)$ counts the final ones of $n$. Equality with zero requires $k=n$ and all ones of $n$ to be final, that is, $n=2^r-1$ including $n=0$. In that case the scalar is odd. Thus $I(16t,w)/16$ is integral and its reduction is the indicated sum.
\end{proof}

\begin{proposition}\label{eight}
In rows 43a and 43b, $G(16t)\in 8\mathbb Z_2[[t]]$.
\end{proposition}
\begin{proof}
After dividing \eqref{second} by four, the coefficient of $Q_i I(16t,w_i)/16$ is $-2d_i$. The ordered coefficient pairs $(-2d_1,-2d_2)$ are
$(960,-495)$ and $(1088,-561)$. In each pair the first is even
and the second odd. By Lemma~\ref{two} the division is legitimate over $\mathbb Z_2$. Equations \eqref{mod2} now give
\[
 G(16t)/4\equiv t-t(1+t)^2\sum_{r\ge0}U^{2^r-1}\pmod2,
 \qquad U=t^2(1+t)^2 .
\]
Over the field of two elements $U=t^2+t^4$, so
\[
 \sum_{r=0}^l U^{2^r}=
 \sum_{r=0}^l(t^{2^{r+1}}+t^{2^{r+2}})=t^2+t^{2^{l+2}}.
\]
The last term tends to zero coefficientwise. Thus
$U\sum_{r\ge0}U^{2^r-1}=t^2$. Canceling $t^2$ in the power series domain shows that $(1+t)^2\sum U^{2^r-1}=1$. The two terms in the reduction of $G(16t)/4$ cancel.
\end{proof}

\section{Proof of the divisibilities}\label{finish}
\begin{proof}[Proof of Theorem~\ref{main}]
By Proposition~\ref{oddG}, the coefficient $C_{n+1}/16^n$ has only powers of two in its denominator. In particular $C_{n+1}/c$ also has this property since $c$ is a power of two. At 2 the argument of Section~\ref{binary} applies when $m$ is even. For the two odd values of $m$, Proposition~\ref{eight} shows that the coefficient $C_{n+1}$ of $t^n$ in $G(16t)$ is divisible by $8=c$ in $\mathbb Z_2$. A rational with only powers of two in its denominator which belongs to $\mathbb Z_2$ is an integer. This proves the theorem for every $n+1\ge1$.
\end{proof}

For example in row 43a,
$p_1(-14)=4-28=-24$ and
$S_2=(-224)(-225)+(-207)\cdot2\cdot(-24)=60336$.
The divisor is $4\cdot2\cdot6=48$, giving $1257$. This odd quotient illustrates the need for the last cancellation.
In row 43b the same length gives
$p_1(18)=40$, $S_2=-256\cdot289-241\cdot2\cdot40=-93264$
and $S_2/48=-1943$. In particular neither divisor in Conjecture 43(iii)
can be doubled uniformly in $n$.

\section{Code and reproducibility}
The public computational supplement is archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25798198}{doi:10.5281/zenodo.25798198} \cite{repro}. The scripts and recorded outputs for this article are in \path{V_Divisibilidades/}. The finite computations are supplementary and do not certify the general proofs.

We used Python 3.12.16 and SymPy 1.14.0 with assertions enabled.
The commands in the directory of the paper are
\begin{verbatim}
python verify.py
python witnesses.py
python integers.py
python valuation.py
\end{verbatim}
The respective recorded outputs are \path{checks.txt},
\path{witnesses.txt}, \path{integers.txt} and \path{valuation.txt}.

\subsection{Rational identities}
The file \path{verify.py} uses the rational function field
$\mathbb Q(z)$ in SymPy. It constructs the four partner pairs
by \eqref{star}, differentiates each of the seventeen endpoints,
and checks \eqref{square} and \eqref{linear}. It prints the
factorizations of $Q_i^2$ and $T$ at the two odd bases.
The file \path{witnesses.py} starts instead from the nine displayed
witnesses, constructs the other eight by the transformation in
Section~\ref{functions} and checks both cleared polynomial identities
for every endpoint. It also verifies $w_1,4w_2,Q_1^2,Q_2^2$ and $T$
against the explicit formulas at each odd base. The signs of the
square roots are fixed by their constant terms.

\subsection{Finite checks of the general results}
The program \path{integers.py} forms the original convolutions over
the integers. It checks all nine divisibilities for $1\le n\le600$
and the odd denominator assertion of Theorem~\ref{odd} for
$0\le j\le200$ through degree $199$ after clearing powers of two.
The file \path{valuation.py} checks Theorem~\ref{exact} and, when
$j\ge1$, Corollary~\ref{next} on this same grid of $40200$ pairs.
A second computation builds the rational coefficients of $F$ and
$A_j$ by the recurrence for $b_n$. It differentiates the two series
separately and checks the exact reduced denominator for the $3136$
pairs $0\le j\le48$, $1\le m\le64$. A further $240$ tests use
indices near powers of two through $m=4098$ to include long strings
of binary carries. These finite coefficient and length checks are
independent of the proofs for all indices.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted substantially with mathematical exploration, development of arguments, literature search, drafting and computational checks. This manuscript combines human-written and AI-generated text. Some parts have been checked and understood by the authors. Independent human review of the complete proof and formal verification remain pending.

\end{document}